\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{cite}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\braket}[2]{\langle #1|#2\rangle}
\newcommand{\proj}[1]{|#1\rangle\langle #1|}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dnorm}[1]{\|#1\|_\diamond}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}

\title{Efficient quantum conditional disclosure of secrets for every function}
\date{December 2026}
\author{}

\begin{document}
\maketitle

\begin{center}
\fbox{\parbox{0.9\textwidth}{\small\textbf{Note.} This text was generated by an AI system. The submitter believes the results are correct and has verified the main construction, but does not fully understand why it works, and makes no claim of priority. A human-written exposition is in preparation.}}
\end{center}

\begin{abstract}
In conditional disclosure of secrets (CDS), Alice holds $x$ and a secret, Bob holds $y$, and each sends one message to a referee who knows $x$ and $y$. The referee should learn the secret exactly when $f(x,y)=1$. For a general function on $n$-bit inputs the best known protocols cost $2^{O(\sqrt{n\log n})}$, both classically and when quantum resources are allowed. We give a CDS protocol, in which only Alice's message is quantum, whose cost is polynomial in $n$ for every $f$. A single instance discloses one bit with constant correctness error. It uses $O(n^3)$ flag states of $O(\log n)$ qubits each and $O(n^4\log n)$ bits of shared randomness and of Bob's message. Its privacy rests on an elementary spectral fact about weighted signed cycles: a balanced cycle has a zero mode, while an unbalanced one has a gap of order $L^{-3}$. Repeating the instance a few times makes the correctness error a small constant, and a Pauli one-time pad turns two such bits into a quantum secret. The amplification theorem of Asadi, Kuroiwa, Leung, May, Pasterski and Waddell then gives, for every $f$ and every $k$, a protocol for conditional disclosure of quantum secrets (CDQS) with $k$-qubit secrets, correctness and privacy errors $2^{-\Omega(k)}$ and cost $O(k\,n^4\log n)$. In particular, error $\varepsilon$ costs $O(\log(1/\varepsilon)\cdot n^4\log n)$ qubits for a one-qubit secret, and the same holds for $f$-routing.
\end{abstract}

\section{Introduction}

\paragraph{Conditional disclosure of secrets.}
Fix a function $f\colon\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$. In a CDS protocol~\cite{GIKM00}, Alice receives $x$ and a secret, and Bob receives $y$. They share randomness, and each sends a single message to a referee who knows $x$ and $y$. If $f(x,y)=1$ the referee must be able to recover the secret. If $f(x,y)=0$ the messages must reveal (almost) nothing about it. For general $f$ and a one-bit secret, the best known protocols cost $2^{O(\sqrt{n\log n})}$~\cite{LVW17}. Lower bounds are much weaker. Perfect CDS requires $\Omega(n)$ communication for some non-explicit functions~\cite{AARV21} and for explicit ones such as inner product~\cite{AHMS20}. With constant errors, no explicit lower bound beyond logarithmic is known~\cite{GKW15}, and Applebaum and Vasudevan showed that going further would require new lower bounds against $\mathsf{AM}^{cc}\cap\mathsf{coAM}^{cc}$~\cite{AV21}. For very long secrets the gap closes: every function admits CDS with amortized cost linear in $n$ per secret bit, once the secret is exponentially long~\cite{AARV21}.

\paragraph{Quantum resources.}
The quantum version, conditional disclosure of quantum secrets (CDQS), allows a quantum secret, quantum messages and shared entanglement~\cite{ABMSV24,AKLMPW25}. Allerstorfer, Buhrman, May, Speelman and Verduyn Lunel showed that CDQS is equivalent, up to small changes in the resources, to $f$-routing~\cite{ABMSV24}. In $f$-routing, two parties holding $x$ and $y$ must, in a single round of simultaneous communication, deliver a qubit to the side selected by $f(x,y)$. It is the attack task for a family of quantum position-verification schemes~\cite{KMS11,BCFGGOS14,BFSS13,BCS22}; see~\cite{May26} for a survey. Generic non-local computation gives $f$-routing with exponential entanglement~\cite{Vai03,BK11,Spe16}, as does the garden-hose model~\cite{BFSS13}. The equivalence with CDQS, together with the classical CDS protocol of~\cite{LVW17}, improved this to $2^{O(\sqrt{n\log n})}$ for every $f$~\cite{ABMSV24}, and this has remained the best known upper bound~\cite{May26,HM26,Bog26}. Lower bounds for $f$-routing and CDQS are logarithmic when both errors are allowed to be constant~\cite{AKLMPW25,Bog26}, and linear for some functions when one side must be perfect~\cite{ACM25,HM26}. Quantum resources are known to help for specific functions~\cite{GMOW26}.

\paragraph{Result.}
Throughout, the cost of a protocol is the size of the shared resource (randomness or entanglement) and of the messages. We show that quantum resources bring this cost down to a polynomial for every function.

\begin{theorem}\label{thm:main}
For every $f\colon\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$ and every integer $k\ge1$ there is a CDQS protocol for $f$ with a $k$-qubit secret, correctness and privacy errors $2^{-\Omega(k)}$, $O(k\,n^4\log n)$ qubits of communication, and a shared resource of $O(k\,n^4\log n)$ qubits.
\end{theorem}

\begin{corollary}\label{cor:eps}
For every $f$ and every $0<\varepsilon\le\frac12$, there is a CDQS protocol for $f$ with a one-qubit secret, correctness and privacy errors at most $\varepsilon$, and communication and shared resources of $O(\log(1/\varepsilon)\cdot n^4\log n)$ qubits. The same bounds hold for CDS of a $\lceil\log(1/\varepsilon)\rceil$-bit classical secret with quantum resources, and for $f$-routing of one qubit with error $\varepsilon$.
\end{corollary}

In the language of position verification, every $f$-routing scheme can be attacked with polynomially many qubits of entanglement and communication.

Repetition alone already gives a polynomial bound, but a poor dependence on the error: the protocol of Section~\ref{sec:rep} reaches error $\varepsilon$ at cost $O(\varepsilon^{-2}\log^2(2/\varepsilon)\cdot n^4\log n)$. The logarithmic dependence in Corollary~\ref{cor:eps} does not need a new gadget. It comes from separating the two jobs that repetition does at once, and letting a quantum error-correcting code amplify privacy and correctness together.

\paragraph{How the protocol is built.}
\begin{enumerate}[leftmargin=*]
\item \emph{One flag} (Section~\ref{sec:flag}). Using one value of a low-degree extension of $f(x,\cdot)$ at a random point, Alice prepares an $L$-dimensional ``background'' state for the referee, with $L=O(n)$. After a unitary the referee can compute, this state is one of two fixed states, $\sigma_+$ if $f(x,y)=1$ and $\sigma_-$ if $f(x,y)=0$. Alternatively Alice can send a fixed ``pulse'' $\ket0$. The state $\sigma_+$ has a zero mode that overlaps half of the pulse, and $\sigma_-\succeq L^{-3}\one$.
\item \emph{One bit, single instance} (Section~\ref{sec:single}). To disclose a bit $b$, Alice sends $m$ flags: all backgrounds if $b=0$, and one pulse at a uniformly random position among backgrounds if $b=1$. If $f=1$ the referee detects the pulse with probability $\frac12$ and never has a false alarm. If $f=0$ the pulse is hidden once $m\gg L^3$, and this many flags is also necessary.
\item \emph{A few repetitions} (Section~\ref{sec:rep}). Repeating $t$ times lowers the correctness error to $2^{-t}$ and raises the privacy error to about $\sqrt{tL^3/m}$. Pushed to error $\varepsilon$, this is where an $\varepsilon^{-2}$ would come from. Here it is used only to reach a small constant error.
\item \emph{From bits to a qubit} (Section~\ref{sec:qubit}). Two bit protocols disclose a Pauli key, which gives a one-qubit CDQS.
\item \emph{Amplification} (Section~\ref{sec:amp}). Encoding a $k$-qubit secret in a good quantum code and running one constant-error CDQS per physical qubit gives errors $2^{-\Omega(k)}$ at $O(k)$ times the cost~\cite{AKLMPW25}.
\end{enumerate}

\paragraph{Constants.}
The constants hidden in $\Omega(k)$ and $O(\cdot)$ are very large (Remark~\ref{rem:constants}), and we make no attempt to optimize them.

\section{Definitions and tools}

Logarithms are to base 2 and $[m]=\{1,\dots,m\}$. For Hermitian operators, $A\preceq B$ means that $B-A$ is positive semidefinite. The fidelity is $F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1$~\cite{Uhl76}. It is invariant under unitaries and multiplicative over tensor products, and satisfies the Fuchs--van de Graaf inequality $\|\rho-\sigma\|_1\le2\sqrt{1-F(\rho,\sigma)^2}$~\cite{FvdG99}. Distances between channels are measured in the diamond norm $\dnorm{\cdot}$~\cite{Kit97}. The Pauli operators are $P_{00}=\one$, $P_{10}=X$, $P_{01}=Z$, $P_{11}=XZ$.

\begin{definition}[Bit CDS with a quantum message]\label{def:bitcds}
Alice holds $x$ and a bit $b$, and Bob holds $y$. They share classical randomness, and Alice may also use private randomness. Alice sends a quantum message and Bob a classical message to the referee, who knows $x$ and $y$. Let $\rho_{x,y,b}$ be the referee's state of both messages. The protocol has
\begin{itemize}
\item \emph{correctness error} $\delta_c$ if for every $(x,y)$ with $f(x,y)=1$ there is a measurement that outputs $b$ with probability at least $1-\delta_c$, for each $b$;
\item \emph{privacy error} $\delta_p$ if for every $(x,y)$ with $f(x,y)=0$ there is a state $\omega_{x,y}$ with $\|\rho_{x,y,b}-\omega_{x,y}\|_1\le\delta_p$ for both values of $b$.
\end{itemize}
\end{definition}

\begin{definition}[CDQS~{\cite{ABMSV24}}; as stated in {\cite[Definition~2]{AKLMPW25}}]\label{def:cdqs}
Alice holds $x$ and a quantum system $\mathsf Q$, Bob holds $y$, and they share a resource state. Each sends one quantum message to the referee. Let $\cN^{x,y}$ be the channel from $\mathsf Q$ to the two messages. The protocol is \emph{$\varepsilon$-correct} if for every $(x,y)$ with $f(x,y)=1$ there is a channel $\cD^{x,y}$ with $\dnorm{\cD^{x,y}\circ\cN^{x,y}-\id}\le\varepsilon$. It is \emph{$\delta$-secure} if for every $(x,y)$ with $f(x,y)=0$ there is a state $\omega_{x,y}$ such that the channel $\cS^{x,y}\colon\rho\mapsto\Tr(\rho)\,\omega_{x,y}$ satisfies $\dnorm{\cS^{x,y}-\cN^{x,y}}\le\delta$.
\end{definition}

Classical shared randomness is a special case of a shared resource state, and classical messages are special cases of quantum messages. We count classical bits as qubits.

\section{Ingredients}

All objects in this section are fixed and public: they are part of the protocol's description.

\subsection{Interpolation along a line}

Let $L$ be the smallest power of two with $L\ge n+2$, so that $n+2\le L\le 2n+2$, and let $\F_L$ be the field with $L$ elements. Fix an enumeration $\lambda_0,\dots,\lambda_{L-1}$ of $\F_L$ (any bijection $\Z_L\to\F_L$) and an $\F_2$-linear map $\ell\colon\F_L\to\F_2$ with $\ell(1)=1$. For example, extend $\{1\}$ to a basis of $\F_L$ over $\F_2$ and let $\ell$ read off the coefficient of $1$. (The field trace does not work in general: $\Tr_{\F_L/\F_2}(1)=\log L\bmod 2$.)

For each $x$, let $G_x\in\F_L[z_1,\dots,z_n]$ be the multilinear extension of $y\mapsto 1-f(x,y)$,
\[
G_x(z)=\sum_{c\in\{0,1\}^n}\bigl(1-f(x,c)\bigr)\prod_{j=1}^n\bigl(c_jz_j+(1-c_j)(1-z_j)\bigr).
\]
It has total degree at most $n$, and $G_x(y)=1-f(x,y)$ for $y\in\{0,1\}^n\subseteq\F_L^n$. For $\lambda\in\F_L$ and $z\in\F_L^n$ define the bit
\[
h_x(\lambda,z)=\begin{cases}\ell\bigl(G_x(\lambda^{-1}z)\bigr) & \lambda\ne0,\\ 0 & \lambda=0.\end{cases}
\]

\begin{lemma}[Power sums]\label{lem:powersums}
If $L$ is a power of two and $q\in\F_L[u]$ has degree at most $L-2$, then $\sum_{u\in\F_L}q(u)=0$.
\end{lemma}

\begin{proof}
By linearity it suffices to treat $q(u)=u^d$ with $0\le d\le L-2$. For $d=0$ the sum is $L\cdot1=0$ in characteristic two. For $1\le d\le L-2$, let $\gamma$ generate the cyclic group $\F_L^\times$ of order $L-1$. Then $\gamma^d\ne1$, and $\sum_{u\ne0}u^d=\sum_{r=0}^{L-2}\gamma^{dr}=(\gamma^{d(L-1)}-1)/(\gamma^d-1)=0$.
\end{proof}

\begin{lemma}[Interpolation along a line]\label{lem:line}
For all $x,y\in\{0,1\}^n$ and all $a\in\F_L^n$,
\[
\sum_{\lambda\in\F_L}h_x(\lambda,\,a+\lambda y)\equiv1-f(x,y)\pmod 2.
\]
\end{lemma}

\begin{proof}
For $\lambda\ne0$, $\lambda^{-1}(a+\lambda y)=y+\lambda^{-1}a$, and $u=\lambda^{-1}$ runs over $\F_L^\times$ as $\lambda$ does. Since $\ell$ is additive and $h_x(0,\cdot)=0$, the left-hand side is $\ell\bigl(\sum_{u\ne0}p(u)\bigr)$ with $p(u)=G_x(y+ua)$. This $p$ is a univariate polynomial of degree at most $n\le L-2$, so by Lemma~\ref{lem:powersums}, $\sum_{u\ne0}p(u)=-p(0)=p(0)=1-f(x,y)\in\{0,1\}$, and $\ell$ fixes $0$ and $1$.
\end{proof}

In words: the points $y+ua$ with $u\ne0$ lie on a line through $y$, and for uniform $a$ each of them is uniformly distributed and independent of $y$. Yet the values of $G_x$ at these points add up to $G_x(y)$, with every interpolation coefficient equal to $1$. This is the instance-hiding idea of Beaver and Feigenbaum~\cite{BF90} (see also~\cite{BFKR97}), and the same line trick underlies the random self-reducibility of low-degree polynomials~\cite{Lip91}.

\subsection{Signed cycles}

Flags live in $\mathbb C^L$, with basis $\{\ket j\}_{j\in\Z_L}$ viewed as the sites of a cycle. Index arithmetic is modulo $L$, and edge $i$ joins sites $i$ and $i+1$. Give the sites the weights $w_0=\frac12$ and $w_j=\frac1{2(L-1)}$ for $j\ne0$. For an edge $i$ and a sign $s\in\{\pm1\}$, the \emph{edge state} is
\[
\ket{e_i(s)}=\frac{\sqrt{w_{i+1}}\,\ket i-s\sqrt{w_i}\,\ket{i+1}}{\sqrt{w_i+w_{i+1}}},
\]
and for a sign pattern $s\in\{\pm1\}^L$ the \emph{background state} is $\sigma_s=\frac1L\sum_{i\in\Z_L}\proj{e_i(s_i)}$. Write $\sigma_+=\sigma_{(+1,\dots,+1)}$ and $\sigma_-=\sigma_{(+1,\dots,+1,-1)}$. The \emph{pulse} is the fixed state $\ket0$.

\begin{lemma}[Only the product of the signs matters]\label{lem:switch}
For $s\in\{\pm1\}^L$, let $D_s$ be diagonal with entries $\gamma_0=1$ and $\gamma_j=s_0\cdots s_{j-1}$ for $1\le j\le L-1$. Then $D_s$ is unitary, $D_s\ket0=\ket0$, and $D_s\sigma_sD_s^\dagger$ equals $\sigma_+$ if $\prod_is_i=+1$ and $\sigma_-$ if $\prod_is_i=-1$.
\end{lemma}

\begin{proof}
For $i\le L-2$, $\gamma_{i+1}=s_i\gamma_i$ gives $D_s\ket{e_i(s_i)}=\gamma_i\ket{e_i(+1)}$. For the last edge, which joins $L-1$ and $0$, the same computation with $\gamma_0=1$ gives $D_s\ket{e_{L-1}(s_{L-1})}=\gamma_{L-1}\ket{e_{L-1}(s_{L-1}\gamma_{L-1})}$, and $s_{L-1}\gamma_{L-1}=\prod_is_i$. The phases cancel in the projectors.
\end{proof}

\begin{lemma}[A zero mode, or a gap]\label{lem:gap}
Let $\ket{v_\star}=\sum_j\sqrt{w_j}\,\ket j$ and $\Pi_\star=\proj{v_\star}$. Then
\begin{enumerate}[label=(\roman*)]
\item $\Tr(\Pi_\star\sigma_+)=0$;
\item $\Tr(\Pi_\star\proj0)=\frac12$;
\item $\sigma_-\succeq L^{-3}\cdot\one$, and hence $\proj0\preceq L^3\sigma_-$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\braket{v_\star}{e_i(+1)}$ is proportional to $\sqrt{w_i}\sqrt{w_{i+1}}-\sqrt{w_{i+1}}\sqrt{w_i}=0$ for every edge. (ii) $|\braket{v_\star}{0}|^2=w_0=\frac12$; this is what the lopsided weights are for.

(iii) Let $v\in\mathbb C^L$ and write $v_j=\sqrt{w_j}\,u_j$. Then $\braket{e_i(s)}{v}=\sqrt{c_i}\,(u_i-su_{i+1})$ with $c_i=w_iw_{i+1}/(w_i+w_{i+1})$. For the sign pattern of $\sigma_-$,
\begin{equation}\label{eq:quadform}
\bra v\sigma_-\ket v=\frac1L\sum_{i\in\Z_L}c_i|d_i|^2,\qquad d_i=u_i-u_{i+1}\ (i\le L-2),\qquad d_{L-1}=u_{L-1}+u_0.
\end{equation}
For each $j$, $\sum_{i=j}^{L-2}d_i+d_{L-1}-\sum_{i=0}^{j-1}d_i=2u_j$, with each $d_i$ appearing once with coefficient $\pm1$. By Cauchy--Schwarz, $4|u_j|^2\le L\sum_i|d_i|^2$, and averaging with the weights, which sum to $1$, gives $\|v\|^2\le\frac L4\sum_i|d_i|^2$. Finally $c_i\ge\frac1{4(L-1)}$ for every edge: it equals $\frac1{4(L-1)}$ if no endpoint is site $0$, and $\frac1{2L}$ otherwise. Hence $\bra v\sigma_-\ket v\ge\frac1L\cdot\frac1{4(L-1)}\cdot\frac4L\|v\|^2\ge\|v\|^2/L^3$.
\end{proof}

\begin{remark}[Signed graphs]\label{rem:signed}
By~\eqref{eq:quadform} and its analogue for general $s$, $\bra v\sigma_s\ket v=\frac1L\sum_ic_i|u_i-s_iu_{i+1}|^2$. This is the quadratic form of the Laplacian of the cycle with edge weights $c_i$ and edge signs $s_i$, in the coordinates $u=W^{-1/2}v$ with $W=\mathrm{diag}(w)$. In the language of signed graphs~\cite{Har53,Zas82}, Lemma~\ref{lem:switch} is switching equivalence, and Lemma~\ref{lem:gap}(i) and (iii) are the familiar fact that the Laplacian of a connected signed graph is singular exactly when the graph is balanced~\cite{Zas82,HLP03}, made quantitative for the unbalanced cycle (compare~\cite{Hou05}). The weights $w_j$ are chosen so that the zero mode of the balanced cycle puts half of its weight on site $0$.
\end{remark}

\subsection{Hiding one state among many}

The next lemma is a fidelity version of the convex-split lemma of Anshu, Devabathini and Jain~\cite{ADJ17}. We include a short proof. For states with $\operatorname{supp}\rho\subseteq\operatorname{supp}\sigma$, write $Q_2(\rho\|\sigma)=\Tr\bigl(\rho\,\sigma^{-1/2}\rho\,\sigma^{-1/2}\bigr)$, with the inverse taken on the support of $\sigma$. The sandwiched R\'enyi divergences are nondecreasing in their order~\cite{MDSFT13}. The divergence of order $\frac12$ is $-\log F(\rho,\sigma)^2$ and that of order $2$ is $\log Q_2(\rho\|\sigma)$, so
\begin{equation}\label{eq:FQ2}
F(\rho,\sigma)^2\ge 1/Q_2(\rho\|\sigma).
\end{equation}

\begin{lemma}[Convex split, fidelity version]\label{lem:split}
Let $\rho,\sigma$ be states with $\rho\preceq c\,\sigma$. For $m\ge1$ let $\Omega=\frac1m\sum_{r=1}^m\sigma^{\otimes(r-1)}\otimes\rho\otimes\sigma^{\otimes(m-r)}$. Then $F(\Omega,\sigma^{\otimes m})^2\ge\bigl(1+(c-1)/m\bigr)^{-1}\ge(1+c/m)^{-1}$.
\end{lemma}

\begin{proof}
Let $\Omega_r$ be the $r$-th term of $\Omega$ and $S=(\sigma^{-1/2})^{\otimes m}$. Then
\[
Q_2(\Omega\|\sigma^{\otimes m})=\frac1{m^2}\sum_{r,r'}\Tr(\Omega_rS\Omega_{r'}S),
\]
and each term factorizes over the $m$ positions. If $r=r'$, position $r$ contributes $Q_2(\rho\|\sigma)$ and every other position contributes $\Tr(\sigma\sigma^{-1/2}\sigma\sigma^{-1/2})=1$. If $r\ne r'$, positions $r$ and $r'$ contribute $\Tr(\rho\,\sigma^{-1/2}\sigma\sigma^{-1/2})=\Tr\rho=1$, and the others contribute $1$. Hence
\[
Q_2(\Omega\|\sigma^{\otimes m})=1+\frac{Q_2(\rho\|\sigma)-1}m.
\]
Conjugating $\rho\preceq c\sigma$ by $\sigma^{-1/2}$ gives $\sigma^{-1/2}\rho\sigma^{-1/2}\preceq c\,\Pi_\sigma$, where $\Pi_\sigma$ projects onto the support of $\sigma$. Since $\rho\succeq0$, $Q_2(\rho\|\sigma)=\Tr(\rho\cdot\sigma^{-1/2}\rho\sigma^{-1/2})\le c\Tr(\rho\Pi_\sigma)=c$. Now apply~\eqref{eq:FQ2}.
\end{proof}

\section{One flag}\label{sec:flag}

A \emph{flag use} is the following gadget. Alice and Bob share a uniformly random pair $(i,z)\in\Z_L\times\F_L^n$.
\begin{itemize}
\item Bob sends the \emph{address} $a=z-\lambda_iy\in\F_L^n$ to the referee.
\item Alice sends a \emph{flag} $\mathsf F\in\mathbb C^L$ to the referee. It is either a background $\ket{e_i(s)}$ with $s=(-1)^{h_x(\lambda_i,z)}$, or the pulse $\ket0$.
\end{itemize}
The referee never sees $i$ or $z$. Alice prepares a background from $x$, $i$ and $z$ alone, without knowing $y$. The address requires no knowledge of $x$.

For an address $a$, let $s^a\in\{\pm1\}^L$ be the sign pattern with entries $s^a_i=(-1)^{h_x(\lambda_i,\,a+\lambda_iy)}$, which the referee can compute from $x$, $y$ and $a$. Let
\[
W=\sum_{a\in\F_L^n}\proj a_{\mathsf A}\otimes(D_{s^a})_{\mathsf F},\qquad \mu=L^{-n}\sum_{a\in\F_L^n}\proj a.
\]
$W$ is a unitary fixed by public data and the classical address, so applying it does not change what the referee can distinguish.

\begin{lemma}[The referee's view of one flag]\label{lem:flag}
Let $p=+$ if $f(x,y)=1$ and $p=-$ if $f(x,y)=0$. Let $\tau^{\mathrm{bg}}$ and $\tau^{\mathrm{pulse}}$ be the joint states of address and flag for a background and for the pulse. Then
\[
W\tau^{\mathrm{bg}}W^\dagger=\mu\otimes\sigma_p\qquad\text{and}\qquad W\tau^{\mathrm{pulse}}W^\dagger=\mu\otimes\proj0.
\]
\end{lemma}

\begin{proof}
For each $i$ the map $z\mapsto a=z-\lambda_iy$ is a bijection, so we may average over $(i,a)$ with $z=a+\lambda_iy$. A background then gives $\tau^{\mathrm{bg}}=L^{-n}\sum_a\proj a\otimes\frac1L\sum_i\proj{e_i(s^a_i)}=L^{-n}\sum_a\proj a\otimes\sigma_{s^a}$. By Lemma~\ref{lem:line}, $\prod_is^a_i=(-1)^{1-f(x,y)}$ for every $a$, and Lemma~\ref{lem:switch} gives $D_{s^a}\sigma_{s^a}D_{s^a}^\dagger=\sigma_p$. The pulse gives $\mu\otimes\proj0$, which $W$ leaves unchanged because $D_s\ket0=\ket0$.
\end{proof}

\begin{remark}[Why the referee must not see $i$]\label{rem:hidei}
If the referee knew $i$, a background would be the pure state $\ket{e_i(s)}$. Unless edge $i$ touches site $0$, that state is orthogonal to the pulse, and the referee could tell pulses from backgrounds whatever $f(x,y)$ is. The signed-cycle structure appears only in the uniform mixture over edges.
\end{remark}

One flag use costs $(n+1)\log L$ bits of shared randomness, $\log L$ qubits from Alice and $n\log L$ bits from Bob.

\section{One bit, single instance}\label{sec:single}

\begin{center}
\fbox{\parbox{0.92\textwidth}{
\textbf{Protocol 1: bit CDS, single instance, parameter $m$}\\[3pt]
\emph{Shared randomness.} Independent uniform pairs $(i_r,z_r)\in\Z_L\times\F_L^n$ for $r\in[m]$.\\
\emph{Alice's private randomness.} A uniform position $j\in[m]$.\\
\emph{Alice} (input $x$, secret bit $b$) sends flags $\mathsf F_1,\dots,\mathsf F_m$. Flag $r$ is the pulse $\ket0$ if $b=1$ and $r=j$, and the background $\ket{e_{i_r}(s)}$ with $s=(-1)^{h_x(\lambda_{i_r},z_r)}$ otherwise.\\
\emph{Bob} (input $y$) sends the addresses $a_r=z_r-\lambda_{i_r}y$ for $r\in[m]$.\\
\emph{Referee} (knows $x,y$). For each $r$, apply $D_{s^{a_r}}$ to $\mathsf F_r$ and measure $\{\Pi_\star,\one-\Pi_\star\}$; the flag \emph{clicks} on outcome $\Pi_\star$. Output $1$ if some flag clicks and $0$ otherwise.
}}
\end{center}

By Lemma~\ref{lem:flag}, and since the flag uses are independent, after the referee's unitaries his state is
\begin{equation}\label{eq:view}
\mu^{\otimes m}\otimes\sigma_p^{\otimes m}\ \text{ if } b=0,\qquad
\mu^{\otimes m}\otimes\Omega_p\ \text{ if } b=1,\qquad
\Omega_p=\frac1m\sum_{r=1}^m\sigma_p^{\otimes(r-1)}\otimes\proj0\otimes\sigma_p^{\otimes(m-r)}.
\end{equation}
The addresses are uniform and carry no information. The flags are $m$ backgrounds, with one of them replaced by the pulse at a uniformly random position if $b=1$.

\begin{lemma}\label{lem:single}
Protocol 1 is a bit CDS (Definition~\ref{def:bitcds}) with correctness error $\frac12$ and privacy error $2\sqrt{L^3/m}$. More precisely:
\begin{enumerate}[label=(\alph*)]
\item If $f(x,y)=1$, the referee outputs $0$ with certainty when $b=0$, and outputs $1$ with probability $\frac12$ when $b=1$.
\item If $f(x,y)=0$, let $\omega_{x,y}$ be the referee's state for $b=0$. Then $F(\rho_{x,y,1},\omega_{x,y})^2\ge(1+L^3/m)^{-1}$, and so $\|\rho_{x,y,1}-\omega_{x,y}\|_1\le2\sqrt{L^3/m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $p=+$. By Lemma~\ref{lem:gap}(i), a flag in $\sigma_+$ never clicks. By Lemma~\ref{lem:gap}(ii), the pulse clicks with probability $\frac12$.

(b) Here $p=-$. By~\eqref{eq:view}, and since the fidelity is invariant under unitaries and multiplicative over tensor products, $F(\rho_{x,y,1},\omega_{x,y})=F(\Omega_-,\sigma_-^{\otimes m})$. Lemma~\ref{lem:gap}(iii) gives $\proj0\preceq L^3\sigma_-$, so Lemma~\ref{lem:split} with $c=L^3$ gives the fidelity bound. Then $1-F^2\le1-(1+L^3/m)^{-1}\le L^3/m$, and Fuchs--van de Graaf gives the trace-norm bound.
\end{proof}

Both the decoding measurement and the privacy argument are explicit. A non-constructive, Uhlmann-type step~\cite{Uhl76} enters only through the conversion to $f$-routing in Section~\ref{sec:amp}.

Privacy must hold against every measurement, which is why part (b) uses the operator inequality $\proj0\preceq L^3\sigma_-$ rather than any property of the decoding test. The decoding test alone would suggest that $m\approx L^2$ suffices, since $\Tr(\Pi_\star\sigma_-)=2/L^2$. The next proposition shows that the cubic dependence cannot be improved for this gadget.

\begin{proposition}[$m=\Omega(L^3)$ is necessary]\label{prop:necessary}
There is a unit vector $\ket{\hat v}\in\mathbb C^L$ with $|\braket{\hat v}{0}|^2\ge\frac23$ and $\bra{\hat v}\sigma_-\ket{\hat v}\le\pi^2/(3L^3)$. Consequently, for $f(x,y)=0$, the privacy error of Protocol~1 is at least $\frac23-m\pi^2/(3L^3)$, and privacy error below $\frac13$ requires $m>L^3/\pi^2$.
\end{proposition}

\begin{proof}
Recall that $L\ge4$. Take $u_j=\cos(\pi j/L)$ for $0\le j\le L-1$, $v_j=\sqrt{w_j}\,u_j$, and $\ket{\hat v}=v/\|v\|$. Since $\sum_{j=0}^{L-1}\cos^2(\pi j/L)=L/2$ for $L\ge2$,
\[
\|v\|^2=\frac12+\frac1{2(L-1)}\sum_{j=1}^{L-1}\cos^2\frac{\pi j}L=\frac12+\frac{L-2}{4(L-1)}\in\Bigl[\tfrac23,\tfrac34\Bigr)\qquad(L\ge4),
\]
so $|\braket{\hat v}0|^2=\frac12/\|v\|^2>\frac23$. In~\eqref{eq:quadform}, setting $u_L=-u_0=\cos\pi$ makes every $d_i=\cos\frac{\pi i}L-\cos\frac{\pi(i+1)}L=2\sin\frac{\pi(2i+1)}{2L}\sin\frac\pi{2L}$, including $i=L-1$. Using $\sin^2\frac\pi{2L}\le\frac{\pi^2}{4L^2}$, $\sum_{i\in\Z_L}\sin^2\frac{\pi(2i+1)}{2L}=\frac L2$, $c_i=\frac1{4(L-1)}$ for the $L-2$ edges that avoid site $0$, and $c_i=\frac1{2L}$ with $|d_i|^2\le4\sin^4\frac\pi{2L}$ for the two edges at site $0$,
\[
L\bra v\sigma_-\ket v=\sum_ic_i|d_i|^2\le\frac{\pi^2}{L^2}\Bigl(\frac{L}{8(L-1)}+\frac{\pi^2}{4L^3}\Bigr)\le\frac{\pi^2}{L^2}\cdot0.21\qquad(L\ge4).
\]
Dividing by $\|v\|^2\ge\frac23$ gives $\bra{\hat v}\sigma_-\ket{\hat v}\le0.315\,\pi^2/L^3<\pi^2/(3L^3)$.

For the consequence, let the referee apply his unitaries and measure $\{\proj{\hat v},\one-\proj{\hat v}\}$ on every flag, outputting $1$ if any outcome is $\hat v$. By~\eqref{eq:view} with $p=-$ and a union bound, he outputs $1$ with probability at most $m\pi^2/(3L^3)$ if $b=0$, and at least $\frac23$ if $b=1$. So $\|\rho_{x,y,1}-\rho_{x,y,0}\|_1\ge2\bigl(\frac23-m\pi^2/(3L^3)\bigr)$, while any $\omega_{x,y}$ as in Definition~\ref{def:bitcds} gives $\|\rho_{x,y,1}-\rho_{x,y,0}\|_1\le2\delta_p$.
\end{proof}

\section{A few repetitions}\label{sec:rep}

Correctness error $\frac12$ is too large for the amplification step in Section~\ref{sec:amp}, and repetition fixes it.

\begin{center}
\fbox{\parbox{0.92\textwidth}{
\textbf{Protocol 2: bit CDS with $t$ groups, parameters $t,m$}\\[3pt]
Run $t$ independent copies of Protocol~1 with the same secret bit $b$. Each copy, or \emph{group}, has its own shared randomness and its own pulse position. The referee outputs $1$ if some flag in some group clicks, and $0$ otherwise.
}}
\end{center}

\begin{lemma}\label{lem:groups}
Protocol 2 is a bit CDS with correctness error $2^{-t}$ and privacy error $2\sqrt{tL^3/m}$. It uses $tm$ flag uses.
\end{lemma}

\begin{proof}
If $f(x,y)=1$ and $b=0$, no flag ever clicks. If $b=1$, the $t$ pulses click independently with probability $\frac12$ each, so the referee errs with probability $2^{-t}$. If $f(x,y)=0$, let $\omega_{x,y}$ be the state for $b=0$. By multiplicativity, $F(\rho_{x,y,1},\omega_{x,y})^2=F(\Omega_-,\sigma_-^{\otimes m})^{2t}\ge(1+L^3/m)^{-t}\ge1-tL^3/m$ by Bernoulli's inequality, and Fuchs--van de Graaf finishes the proof.
\end{proof}

Repetition lowers the correctness error but raises the privacy error: each group hides one more pulse. The only remaining lever for privacy is $m$. Reaching privacy error $\delta$ with Protocol~2 needs $m\approx4tL^3/\delta^2$, and with $t\approx\log(1/\delta)$ this gives the cost $O(\varepsilon^{-2}\log^2(2/\varepsilon)\cdot n^4\log n)$ quoted in the introduction. Here we stop at a constant error.

\begin{lemma}[Constant-error bit CDS]\label{lem:const}
For every constant $c\in(0,1)$, taking $t=\lceil\log(1/c)\rceil$ and $m=\lceil4tL^3/c^2\rceil$ gives a bit CDS with correctness and privacy errors at most $c$. It uses $O(n^3)$ flag uses, hence $O(n^4\log n)$ bits of shared randomness, $O(n^3\log n)$ qubits from Alice and $O(n^4\log n)$ bits from Bob. The constants depend on $c$.
\end{lemma}

\begin{proof}
$2^{-t}\le c$ and $2\sqrt{tL^3/m}\le c$. The number of flag uses is $tm=O(L^3)$ for constant $c$, and $L=O(n)$.
\end{proof}

\section{From bits to a qubit}\label{sec:qubit}

A quantum secret can be hidden with a classical key: Alice encrypts it with a Pauli one-time pad~\cite{AMTW00} and discloses the key~\cite[Section~1]{AKLMPW25}.

\begin{center}
\fbox{\parbox{0.92\textwidth}{
\textbf{Protocol 3: one-qubit CDQS from a bit CDS $\Pi$}\\[3pt]
\emph{Alice} (input $x$, secret qubit $\mathsf Q$) samples a uniform key $\kappa=(\kappa_1,\kappa_2)\in\{0,1\}^2$ and sends $\mathsf C=P_\kappa\mathsf Q$ to the referee. She runs two independent copies of $\Pi$, with secret bits $\kappa_1$ and $\kappa_2$.\\
\emph{Bob} (input $y$) runs his side of the two copies of $\Pi$.\\
\emph{Referee.} Decode each copy of $\Pi$ to get $\hat\kappa=(\hat\kappa_1,\hat\kappa_2)$, apply $P_{\hat\kappa}^\dagger$ to $\mathsf C$, and output $\mathsf C$.
}}
\end{center}

\begin{lemma}\label{lem:pad}
If $\Pi$ has correctness error $\delta_c$ and privacy error $\delta_p$, Protocol~3 is a CDQS for $f$ with a one-qubit secret that is $4\delta_c$-correct and $2\delta_p$-secure. Its cost is twice that of $\Pi$, plus one qubit.
\end{lemma}

\begin{proof}
Fix $(x,y)$ and let $\rho^{(1)}_\beta$ and $\rho^{(2)}_\beta$ be the referee's states of the two copies of $\Pi$ for secret bit $\beta$. Write $\tau_\kappa=\rho^{(1)}_{\kappa_1}\otimes\rho^{(2)}_{\kappa_2}$. Then
\[
\cN^{x,y}(\rho)=\frac14\sum_\kappa P_\kappa\rho P_\kappa^\dagger\otimes\tau_\kappa.
\]

\emph{Correctness.} Let $f(x,y)=1$ and let $\{E_{\hat\kappa}\}$ be the product of the two decoding measurements, so $\Pr[\hat\kappa\ne\kappa]=1-\Tr(E_\kappa\tau_\kappa)\le2\delta_c$ for each $\kappa$. The decoder gives
\[
\cD\circ\cN-\id=\frac14\sum_\kappa\sum_{\hat\kappa\ne\kappa}\Tr(E_{\hat\kappa}\tau_\kappa)\bigl(\cU_{\hat\kappa,\kappa}-\id\bigr),
\]
where $\cU_{\hat\kappa,\kappa}$ is conjugation by $P_{\hat\kappa}^\dagger P_\kappa$. Each $\cU_{\hat\kappa,\kappa}-\id$ has diamond norm at most $2$, and the weights sum to at most $2\delta_c$ for each $\kappa$, so $\dnorm{\cD\circ\cN-\id}\le4\delta_c$.

\emph{Privacy.} Let $f(x,y)=0$, let $\omega^{(1)},\omega^{(2)}$ be the simulator states of the two copies, and let $\cS(\rho)=\Tr(\rho)\,\frac{\one}2\otimes\omega^{(1)}\otimes\omega^{(2)}$. For any state $\rho_{RQ}$, the Pauli twirl gives $\frac14\sum_\kappa(\one\otimes P_\kappa)\rho(\one\otimes P_\kappa)^\dagger=\rho_R\otimes\frac{\one}2$, so
\[
(\id_R\otimes\cN)(\rho)-(\id_R\otimes\cS)(\rho)=\frac14\sum_\kappa(\one\otimes P_\kappa)\rho(\one\otimes P_\kappa)^\dagger\otimes\bigl(\tau_\kappa-\omega^{(1)}\otimes\omega^{(2)}\bigr).
\]
Its trace norm is at most $\max_\kappa\|\tau_\kappa-\omega^{(1)}\otimes\omega^{(2)}\|_1\le\|\rho^{(1)}_{\kappa_1}-\omega^{(1)}\|_1+\|\rho^{(2)}_{\kappa_2}-\omega^{(2)}\|_1\le2\delta_p$.
\end{proof}

This is a special case of~\cite[Theorem~5]{AKLMPW25}, which converts CDS for $2n$-bit secrets into CDQS for $n$-qubit secrets. Combining Lemmas~\ref{lem:const} and~\ref{lem:pad} gives a constant-error one-qubit CDQS with $O(n^3)$ flag uses.

\section{Amplification and the main result}\label{sec:amp}

\paragraph{Why repetition is not enough, and what to do instead.}
Plain repetition with the same secret amplifies correctness and degrades privacy. The classical amplification theorem of Applebaum, Arkis, Raykov and Vasudevan~\cite{AARV21} amplifies both at once. It encodes the secret with a ramp secret-sharing scheme that also corrects errors, and discloses one share per base instance. Its privacy proof couples the base protocol's message distributions for secrets $0$ and $1$, so that with probability $1-\varepsilon$ the two outputs coincide. Our referee's states are quantum, and two close quantum states need not split into a common part plus small remainders (two non-orthogonal pure states are a counterexample). So that proof does not apply verbatim. The quantum analogue is due to Asadi et al.~\cite{AKLMPW25}. It encodes the secret in a good quantum error-correcting code, runs one base instance per physical qubit, and obtains privacy from correctness on the complementary side by a purification argument.

\begin{theorem}[Amplification; {\cite[Theorems~14 and~15]{AKLMPW25}}, constants adjusted as in Remark~\ref{rem:constants}]\label{thm:amp}
There are absolute constants $c_0\in(0,1)$ and $\gamma>0$ with the following property. Let $\Pi$ be a CDQS for $f$ with a one-qubit secret, correctness and privacy errors at most $c_0$, communication $c$ qubits and a shared resource of $E$ qubits. Then for every $k\ge1$ there is a CDQS for $f$ with a $k$-qubit secret, correctness and privacy errors $O(2^{-\gamma k})$, communication $O(k(c+E))$ and a shared resource of $O(kE)$ qubits.
\end{theorem}

\begin{proof}[Proof outline]
(1) By~\cite[Theorem~4]{AKLMPW25}, an $\varepsilon$-correct, $\delta$-secure CDQS with resource $E$ and messages $c$ gives a $\max\{\varepsilon,2\sqrt\delta\}$-correct $f$-routing protocol with the same resource size and $4(c+E)$ qubits of messages. (2) Encode the $k$-qubit input into a quantum code with $m'=O(k)$ physical qubits that corrects arbitrary errors on $\alpha m'$ qubits, and route each physical qubit with an independent copy of the protocol from step (1). The routing channel is a tensor product of $m'$ channels, each within diamond distance $\varepsilon_r$ of the identity. By~\cite[Theorem~13]{AKLMPW25}, decoding leaves an error below $2\binom{m'}{\alpha m'+1}(e\varepsilon_r)^{\alpha m'+1}$, which is $2^{-\Omega(m')}$ when $\alpha\log(1/(e\varepsilon_r))>H_2(\alpha)$. (3) By~\cite[Theorem~4]{AKLMPW25} again, an $\varepsilon'$-correct routing protocol gives an $\varepsilon'$-correct, $2\sqrt{\varepsilon'}$-secure CDQS with the same resource and message sizes.
\end{proof}

\begin{remark}[On the constants in {\cite[Theorems~14 and~15]{AKLMPW25}}]\label{rem:constants}
As stated, \cite[Theorem~14]{AKLMPW25} uses codes correcting a fraction $\alpha=0.495$ of arbitrary errors, with base error $0.09$. No such codes exist. The quantum Singleton bound~\cite{KL97} gives $2(d-1)\le m'-k$, so a code correcting $t=\lfloor(d-1)/2\rfloor$ errors has $t\le(m'-k)/4<m'/4$. (The rate $0.838$ quoted there comes from evaluating $1-2H_2(2t/m')$ at $2t/m'=0.99$, beyond the range $2t/m'<\frac12$ in which the quantum Gilbert--Varshamov bound for CSS codes~\cite{CS96,Ste96} applies.) The argument goes through with a smaller constant. With $\alpha=0.01$, the bound of~\cite[Remark~12]{AKLMPW25} gives codes of rate $1-2H_2(0.02)\approx0.72$. The condition $\alpha\log(1/(e\varepsilon_r))>H_2(\alpha)\approx0.081$ holds for $\varepsilon_r<1.36\times10^{-3}$, and the side condition $\varepsilon_r<(t+1)/(m'-t-1)\approx0.0101$ of~\cite[Theorem~13]{AKLMPW25} also holds. Since step (1) turns a $c_0$-correct, $c_0$-secure CDQS into routing with error $2\sqrt{c_0}$, the choice $c_0=10^{-7}$ works, giving $\varepsilon_r\approx6.3\times10^{-4}$ and decay of roughly $2^{-0.011\,m'}$. These constants are far from optimal.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $c=c_0/4$ in Lemma~\ref{lem:const} and apply Lemma~\ref{lem:pad}. This gives a one-qubit CDQS with correctness error $c_0$ and privacy error $c_0/2$, using $O(n^3)$ flag uses: communication $O(n^4\log n)$, dominated by Bob's addresses, and a shared resource of $O(n^4\log n)$ bits. Theorem~\ref{thm:amp} gives a $k$-qubit secret with errors $2^{-\Omega(k)}$ at $O(k)$ times these costs.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:eps}]
Choose $k=\Theta(\log(1/\varepsilon))$ large enough that the errors of Theorem~\ref{thm:main} are at most $\varepsilon$. Use one of the $k$ secret qubits and fill the others with a fixed state. Restricting the decoder and simulator to that qubit keeps the errors. For a classical $k$-bit secret, encode it in the computational basis of the $k$-qubit secret and have the referee measure. For $f$-routing, apply~\cite[Theorem~4]{AKLMPW25} as in step (1) of Theorem~\ref{thm:amp}; the error becomes twice the square root of the CDQS error, which is absorbed by enlarging $k$ by a constant factor.
\end{proof}

\begin{remark}[Routing directly]\label{rem:routing}
The factor $4(c+E)$ in the communication comes from the generic conversion in step (1). Any constant-error $f$-routing protocol can be fed to~\cite[Theorem~14]{AKLMPW25} directly, which skips that conversion. A direct construction of constant-error $f$-routing from the flag gadget would therefore reduce the communication in the $f$-routing part of Corollary~\ref{cor:eps}, but we do not pursue it here.
\end{remark}

\section{Discussion}\label{sec:discussion}

\paragraph{Summary of costs.}
Writing $N$ for the number of flag uses, each costs $(n+1)\log L$ bits of shared randomness, $\log L$ qubits from Alice and $n\log L$ bits from Bob.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Protocol & Errors & Flag uses $N$\\
\midrule
single instance & correctness $\tfrac12$ & $m$; nontrivial privacy\\
(Protocol 1) & privacy $2\sqrt{L^3/m}$ & needs $m=\Omega(L^3)$\\[3pt]
$t$ groups & correctness $2^{-t}$ & $tm$; error $\varepsilon$ needs\\
(Protocol 2) & privacy $2\sqrt{tL^3/m}$ & $O(L^3\log^2(2/\varepsilon)/\varepsilon^2)$\\[3pt]
amplified & both $2^{-\Omega(k)}$, & $O(kL^3)$\\
(Theorem~\ref{thm:main}) & for a $k$-qubit secret & \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Where the cost sits.}
Of the four powers of $n$, three come from $m\approx L^3$, which is forced for this gadget (Proposition~\ref{prop:necessary}). The fourth comes from the addresses and the shared randomness: a point of $\F_L^n$ takes about $n\log n$ bits. Alice's quantum message is only $O(n^3\log n)$ qubits per unit of $k$. Bob's message and the shared randomness are classical.

\paragraph{Open problems.}
\emph{The exponent.} The best lower bounds are at most linear~\cite{AKLMPW25,ACM25,HM26,Bog26}. By Proposition~\ref{prop:necessary}, improving on $n^4\log n$ requires either a different way to hide the pulse or a cheaper way to share the edge labels and addresses. \emph{Perfect protocols.} Amplification gives errors $2^{-\Omega(k)}$ but never zero. \emph{Linear resources.} Can every $f$ be handled with $O(n)$ shared qubits and $\mathrm{poly}(n)$ communication? \emph{The classical analogue.} Whether classical CDS needs superpolynomial communication for some function remains open. A positive answer would separate it from the quantum protocol here.

\end{document}